\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Sharp Four-Factor Extremal Measures in a Continuous Sieve Model with M\"obius Constraints},
  pdfauthor={Muhamad Wakid},pdfsubject={Sieve theory and the parity problem},
  pdfkeywords={continuous sieve, M\"obius function, extremal measures, logarithmic simplex}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Si}{\mathcal S}
\newcommand{\pmin}{\mathcal P}
\newcommand{\sig}{\sigma}
\newcommand{\ath}{\operatorname{arctanh}}
\newcommand{\Lop}{\mathcal L}
\newcommand{\calB}{\mathcal B}
\newcommand{\calD}{\mathcal D}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[2]
\title{Sharp Four-Factor Extremal Measures in a\\
Continuous Sieve Model with M\"obius Constraints}
\author{Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}}
\date{}
\begin{document}
\lefthyphenmin=3\relax\righthyphenmin=3\relax
\maketitle

\begin{abstract}
We determine how much mass can be removed from the prime atom of a
continuous sieve while preserving total mass, the mean M\"obius sign
and the distributions of all sublists of sum below $c$. Changes are
confined to at most four factors of logarithmic size at least $a$,
with no proper subsum in $[c,1-c]$. For $2/25\le a<1/3$ and
$0<c<1/2$ the minimum surviving mass is $[1-2D(a,c)]_+$, where $D$
is the reference mass of admissible quadruples with all entries below
$c$. Near $1/2$ we choose the removed triples according to the deficit
in the two-factor density. For $c_\dagger\le c<1/2$, where
$D(2/25,c_\dagger)=1/2$, the formula holds for all $0<a<1/3$.
Complete removal is then equivalent to $a\le a_*(c)$ for a strictly
increasing real analytic function $a_*$. For $1/3<c\le91/200$
we determine a second transition at which the triple mass becomes
decisive. At $a=21/250$ and $4892/10000\le c<1/2$, complete
removal is possible, yet fixing the signed count of entries at most
$229/500$ forces surviving mass greater than $50/99$. With changes
through five factors and a signed pair constraint, we obtain the
exact minimum $1-4D_5(a,c)$ when $c\le3a$, where $D_5$ is the
corresponding quintuple mass.
\end{abstract}
\noindent{\small\textit{2020 MSC.} Primary 11N35. Secondary 11N25, 11N36, 11P32.\par}
\noindent{\small\textit{Keywords.} Sieve methods, parity problem, M\"obius function,
logarithmic simplices, extremal measures.\par}

\section{Introduction and main results}\label{sec:intro}

For a squarefree integer $m=p_1\cdots p_k>1$, write
$x_i=\log p_i/\log m$. Then $\sum_i x_i=1$, a divisor corresponds to
a sublist of $x$, and $\mu(m)=(-1)^k$. A prime gives the point $(1)$.
We ask how much mass must remain at $(1)$ when the distributions of
small sublists and the mean sign are prescribed.

An attained minimum of zero exhibits a parity obstruction in this
model. The observations admit a measure with no prime mass. Changes
through three factors alone cannot remove any mass when the mean sign
is fixed, as the identities in Lemma~\ref{lem:balance} show. We study
the first possible case, changes through four factors. The main issue
is whether the necessary bounds obtained by counting sublists can be
attained while preserving their full distributions and nonnegativity.

Fix $0<a<1/3$ and $0<c<1/2$. For $k\ge2$ let
\begin{equation}\label{eq:reference}
 \Si_k(a)=\left\{x\in[a,1]^k:\sum_{i=1}^k x_i=1\right\},\qquad
 \dd\sig_k=\frac{\mathrm dx_1\cdots\mathrm dx_{k-1}}{k!\,x_1\cdots x_k},
\end{equation}
where $x_k=1-\sum_{i<k}x_i$. Put $\Si_1=\{(1)\}$, $\sig_1=\delta_{(1)}$
and $\sig=\sum_{k\ge1}\sig_k$ on the disjoint union of the layers.
The coordinates are labelled. The factor $1/k!$ accounts for permutations.
All masses are in units of $\sig_1(\Si_1)=1$.

For a finite nonnegative symmetric measure $\nu\ll\sig$ write
\begin{equation}\label{eq:delta}
 \Delta f=\int f\dd(\nu-\sig),\qquad
 \mu(x)=(-1)^k,\qquad P_1(x)=\ind_{\{k=1\}}\quad(x\in\Si_k).
\end{equation}
Call a point \emph{admissible} if
\begin{equation}\label{eq:gap}
 x_J:=\sum_{i\in J}x_i\notin[c,1-c]\qquad
 (\varnothing\ne J\subsetneq\{1,\ldots,k\}).
\end{equation}
This restriction applies only where the density of $\nu$ differs from one.
For every bounded symmetric measurable function $g$ of $j$ variables set
\begin{equation}\label{eq:marks}
 A_j(g)(x)=\sum_{\substack{|J|=j\\x_J<c}}g((x_i)_{i\in J}),
 \qquad A_j=A_j(1).
\end{equation}
Thus $A_j$ counts the small $j$-element subsets.

For $K\ge2$ let $\mathcal M_K(a,c)$ consist of the measures above for which
$\nu-\sig$ vanishes outside the admissible points of layers $k\le K$ and
\begin{equation}\label{eq:profiles}
 \Delta 1=\Delta\mu=0,\qquad
 \Delta A_j(g)=0\quad(1\le j<K,\ \text{all }g).
\end{equation}
The ordinary conditions in \eqref{eq:profiles} retain the joint distributions
of the marked coordinates. The sole condition involving the sign is $\Delta\mu=0$.
Write
\[
 \pmin_K(a,c)=\inf_{\nu\in\mathcal M_K(a,c)}\nu(\Si_1),
 \qquad [t]_+=\max(t,0).
\]
Let $\calB$ and $\calD$ consist of the admissible points of $\Si_3(a)$ and
$\Si_4(a)$, respectively, with all entries below $c$. For triples the
coordinate restriction already implies \eqref{eq:gap}. Put
\begin{equation}\label{eq:BD}
 B=B(a,c)=\sig_3(\calB),\qquad D=D(a,c)=\sig_4(\calD).
\end{equation}

\begin{theorem}[Four-factor minimum]\label{thm:four}
If $2/25\le a<1/3$ and $0<c<1/2$, then
\begin{equation}\label{eq:exactfour}
 \pmin_4(a,c)=1-\min\{1,2B(a,c),2D(a,c)\}=[1-2D(a,c)]_+ .
\end{equation}
The minimum is attained by a measure of bounded density. For all
$0<a<1/3$, $0<c<1/2$ and $\nu\in\mathcal M_4(a,c)$ one has
\begin{equation}\label{eq:pair}
 \Delta(\mu A_2)=-3\rho,\qquad \rho=1-\nu(\Si_1).
\end{equation}
\end{theorem}

A loss of $\rho$ at the atom forces a loss of $\rho/2$ on each of
$\calB$ and $\calD$. Once the small pairs have been restored, the
necessary correction on the two-factor layer can have either sign.
For $c$ close to $1/2$ we first remove triples whose small coordinates
compensate for the negative part of this correction. We then distribute
the remaining removal over the available triples. The comparison of
$B$ with $D$ uses a separate argument in which a small pair is merged
into a single coordinate.

\begin{theorem}[Transition curve]\label{thm:curve}
There is a unique $c_\dagger\in(0,1/2)$ such that
\begin{equation}\label{eq:parameters}
 D(2/25,c_\dagger)=\tfrac12,\qquad
 \frac{4863}{10000}<c_\dagger<\frac{4864}{10000}.
\end{equation}
For $c_\dagger\le c<1/2$ and every $0<a<1/3$,
\begin{equation}\label{eq:curve}
 \pmin_4(a,c)=[1-2D(a,c)]_+ .
\end{equation}
The minimum is attained by a bounded density. For each such $c$ the
equation
\begin{equation}\label{eq:root}
 D(a_*(c),c)=\tfrac12
\end{equation}
has a unique solution, with $a_*(c_\dagger)=2/25$ and
$2/25\le a_*(c)<1/10$. The function $a_*$ is real analytic, extends
analytically across $c_\dagger$, and satisfies $a_*'(c)>0$. Moreover,
\begin{equation}\label{eq:iff}
 \pmin_4(a,c)=0\quad\Longleftrightarrow\quad a\le a_*(c).
\end{equation}
\end{theorem}

The triple-mass bound $2B$ does not reduce the removable mass in
Theorem~\ref{thm:four}. It can do so at smaller cutoffs.

\begin{theorem}[Transition to the triple bound]\label{thm:small}
For $0<a<1/3$ and $0<c\le91/200$,
\begin{equation}\label{eq:small}
 \pmin_4(a,c)=1-2\min\{B(a,c),D(a,c)\},
\end{equation}
with attainment by a bounded density. For each $1/3<c\le91/200$
there is a unique $a_B(c)\in(0,2/25)$ at which $B=D$.
For $a<a_B(c)$ one has $B<D$, and for $a>a_B(c)$ one has $D\le B$.
The function $a_B$ is real analytic on either side of $2/5$.
At $2/5$ its first two derivatives are continuous and its one-sided
third derivatives differ.
\end{theorem}

For example, at $a=1/200$ and $c=9/20$ one has $B<1/2<D$.
Thus the quadruple mass alone would allow complete removal, whereas
the exact minimum is positive.

We next ask what one additional signed observation can detect. At
$a=21/250$ and $4892/10000\le c<1/2$, complete removal is possible.
If $B_b$ counts entries at most $b=229/500$, the additional condition
$\Delta(\mu B_b)=0$ forces $\nu(\Si_1)>50/99$.
Corollary~\ref{cor:separate} gives the precise range of this separation.
By \eqref{eq:pair} the additional condition $\Delta(\mu A_2)=0$ fixes the
atom exactly through four factors. We also study this observation
when a fifth layer may change.

\subsection{Relation to earlier work}

The problem here is one of attainment with a fixed lower cutoff and a
fixed number of layers. We prescribe the ordinary distributions and
one global signed average, and determine when the mass bounds for
the prime atom can be realized by a nonnegative measure. In particular,
the proof has to control a signed correction on a lower-dimensional
simplex.

Ford~\cite[Theorem~2 and the ensuing discussion]{Ford} distinguishes
global M\"obius cancellation from cancellation on multiples.
Ford and Maynard~\cite[Definitions~4.3--4.5]{FM} formulate sieve
constraints in terms of exponent vectors, forbidden subsums and
fragmentation. Here their parameters are
\[
 (\gamma,\theta,\nu_{\mathrm{FM}})=(1/2,c,1-2c),\qquad \eta=a .
\]
These parameters satisfy (1.1) of~\cite{FM} since $0<c<1/2$ and
$0<1-2c\le1-c$. In their fundamental region the entries are below $1/2$, so the gap
forces each of them below $c$. With the cutoff $\eta$, the parts of
this region of lengths three and four are $\calB$ and $\calD$.

To compare the ordinary observations, extend
$f=\mathrm d\nu/\mathrm d\sig-1$ by zero to vectors with an entry
below $a$. Marking $j$ coordinates in layer $k$ gives the factor
$\binom{k}{j}/k!=1/(j!(k-j)!)$. Fubini's theorem and arbitrary
symmetric tests in \eqref{eq:profiles} therefore give the completion
relation \cite[(6.2)]{FM} almost everywhere for marked sums below $c$.
The empty observation is total mass. The gap gives zero for marked
sums in $[c,1/2]$. This comparison concerns the integral relation
alone. The arithmetic construction in
\cite[Theorem~6.3]{FM} requires the support and regularity conditions
of their Definition~6.2 as well as a pointwise completion relation.
Their Theorem~6.4 gives the corresponding fragmentation formula.
The special family of~\cite[Section~8.1]{FM} has
$\gamma=1-\theta$, $\nu_{\mathrm{FM}}=1-3\theta$.

Aquila~\cite[Sections~2.2--2.3 and Remark~6.1]{Aquila1} considers
signed completion integrals and balances three- and four-factor terms
in a construction allowing higher layers. The kernels in
\cite[Section~13.3]{Aquila2} give both necessary mass bounds in
\eqref{eq:exactfour}. We derive their specialization in
Section~\ref{sec:balance}. Our four-factor results establish joint
sufficiency in the stated regions and identify which bound determines
the minimum. We compare the five-factor estimates separately in
Section~\ref{sec:five}.

Feng~\cite[Theorems~1.1 and~1.4]{Feng1} proves interpolation results
for finite data and signed prefix profiles with a cutoff that may
depend on the prescribed data. At a fixed cutoff,
\cite[Theorem~1.5]{Feng1} gives a stability bound for the singleton.
Feng~\cite[Theorem~1.1]{Feng2} determines the critical exponent for
decay of the cutoff as the ordinary observation level tends to one.
Equation~\eqref{eq:root} describes the cutoff for removal with at
most four changing layers and a varying forbidden interval.

Sections~\ref{sec:balance}--\ref{sec:positive} construct the measure
and control its two-factor density. Sections~\ref{sec:volumes}
and~\ref{sec:transition} compare the masses and prove the transition
theorems. Section~\ref{sec:scalar} determines the minimum under four
scalar moment conditions. Section~\ref{sec:five} treats the signed
pair count. Section~\ref{sec:application} translates the scalar
inequality into a conditional statement about reflected primes.
All extremal assertions concern the continuous model.

\section{Mass identities and the extremizer}\label{sec:balance}

Call a coordinate small if it is below $c$, and large if it exceeds
$1-c$. Every coordinate of an admissible point is of one of these two types.
At most one can be large. Write $\tau=\nu-\sig$, $t_k=\tau(\Si_k)$ and
$\rho=-t_1$.

\begin{lemma}\label{lem:balance}
Suppose that changes are confined to the admissible points through layer
four and that all the conditions in \eqref{eq:profiles} except possibly
$\Delta\mu=0$ hold. Put $b_3=\tau(\calB)$ and $d_4=\tau(\calD)$. Then
\begin{equation}\label{eq:identities}
 -\rho=2b_3,\qquad \Delta\mu=6(d_4-b_3),\qquad
 \Delta(\mu A_2)=6d_4.
\end{equation}
\end{lemma}

\begin{proof}
An admissible quadruple with a large coordinate has exactly one small
triple. The coordinates of this triple determine the fourth coordinate.
No other changed point carries a small triple. By symmetry and
$\Delta A_3(g)=0$ for every $g$, the restriction of $\tau$ to these
quadruples vanishes. Thus $t_4=d_4$.

Let $u_3$ be the change on triples with a large coordinate. Such a triple
has one small pair and a triple in $\calB$ has none. Every admissible
quadruple has three small pairs, one from each complementary pair of pairs.
Consequently $\Delta A_2=0$ gives $u_3=-3d_4$, and
$\Delta(\mu A_2)=-u_3+3d_4=6d_4$. Counting small singletons gives
\[
 t_2+3b_3+2u_3+4d_4=0.
\]
Hence $t_2=-3b_3+2d_4$ and $t_3=b_3-3d_4$. Substitution into
$\sum_{k=1}^4t_k=0$ and $\sum_{k=1}^4(-1)^kt_k=\Delta\mu$ proves
the remaining assertions.
\end{proof}

In the notation of~\cite[Section~13.3]{Aquila2}, the first two identities
are the contributions of the kernels $(-\ell,t)$ on $\calB$ and $\calD$.
They take the values $(2,-6)$ and $(0,6)$, respectively. Indeed the
numbers of subsets of sum greater than $1/2$, in increasing order of
cardinality, are $(0,3,1)$ and $(0,3,4,1)$.

If $\Delta\mu=0$, Lemma~\ref{lem:balance} gives $b_3=d_4=-\rho/2$ and
\eqref{eq:pair}. In particular, if only the first three layers change,
then $d_4=0$ and $\rho=0$. In general nonnegativity yields
\begin{equation}\label{eq:cap}
 \rho\le\min\{1,2B,2D\}.
\end{equation}
Without the mean sign condition the exact minimum is $[1-2B]_+$.
Indeed, for $\rho=\min\{1,2B\}>0$ remove $\rho$ from the atom and a
uniform fraction of total mass $\rho/2$ from $\calB$. For each removed
triple place one copy of its mass at $(s,1-s)$ for each of its three
entries $s$, averaging over both orders. This restores the small
singletons and the total mass. When $\rho=0$ take $\nu=\sig$.

\subsection{Restoring the ordinary distributions}

Fix $0<\rho\le\min\{1,2B,2D\}$. Choose symmetric measures
\begin{equation}\label{eq:remove}
 0\le\lambda\le\sig_3|_{\calB},\qquad
 0\le\kappa\le\sig_4|_{\calD},\qquad
 \lambda(\calB)=\kappa(\calD)=\rho/2 .
\end{equation}
One choice is to multiply the two restricted measures by $\rho/(2B)$
and $\rho/(2D)$, respectively. We will also use a choice that gives
more weight to certain triples. Subtract $\rho$ at the atom and
subtract $\lambda,\kappa$ on their respective layers.

All pushforwards below are symmetrized by averaging over permutations of
the target coordinates. For each small pair $(x,y)$ in a quadruple of
$\kappa$, place a copy of the mass at $(x,y,1-x-y)$. Denote the resulting
measure by $U$. The third coordinate is large, so the new triple has
exactly the prescribed small pair. This restores every $A_2(g)$.

For a measure $\gamma$ let $L\gamma$ be the measure on $[a,c)$ defined by
$\int g\dd(L\gamma)=\int A_1(g)\dd\gamma$. The missing singleton measure is
\begin{equation}\label{eq:singleton}
 \beta=L\lambda+L\kappa-LU.
\end{equation}
Let $R\beta$ denote its symmetrized image under $s\mapsto(s,1-s)$. Each
such pair has just one small coordinate, so $LR\beta=\beta$. Thus
\begin{equation}\label{eq:nu}
 \nu=\sig-\rho\delta_{(1)}-\lambda-\kappa+U+R\beta
\end{equation}
satisfies all the ordinary distribution conditions. All added points
satisfy \eqref{eq:gap}. The mass of $U$ is $3\rho/2$ and that of $\beta$ is
$3\rho/2+4\rho/2-2(3\rho/2)=\rho/2$. The net changes on each parity
class are therefore zero.

Each projection used here has full rank in the free coordinates. Since
$a>0$, the source densities are bounded and their fibres have bounded
volume. The resulting densities relative to the corresponding $\sig_k$
are bounded as well. Only $\sig_2+R\beta$ remains to be checked for
nonnegativity.

\section{Nonnegativity of the two-factor density}\label{sec:positive}

For $x\in\calD$ join two coordinates by an edge if their sum is below $c$.
The graph has three edges, no two of which are disjoint. It is either a
star or a triangle with an isolated vertex. At a marked vertex $i$ the
measure $LU-L\kappa$ counts $\deg(i)-1$. This is also the coefficient
obtained from the truncated Linnik function of~\cite[(5.1), (6.3)]{FM}.
After deleting $i$, the partition into three singletons contributes
$2$, and each
of the $3-\deg(i)$ remaining small pairs contributes $-1$.

Define the positive measure $W_{a,c}$ by
\begin{equation}\label{eq:W}
 \int g\dd W_{a,c}=\int_{\calD}\sum_{i=1}^4
       [\deg(i)-1]_+\,g(x_i)\dd\sig_4(x).
\end{equation}
Its only contributions come from a star centre with multiplicity two
and a triangle vertex with multiplicity one.
Since $\kappa\le\sig_4|_{\calD}$, retaining the triple contribution
in \eqref{eq:singleton} gives
\begin{equation}\label{eq:betabound}
 \beta\ge L\lambda-W_{a,c}.
\end{equation}
Let $\eta$ be the image of $\sig_2$ under the smaller-coordinate map.
Then $\dd\eta=\dd s/(s(1-s))$ on $[a,1/2)$ and $R\eta=\sig_2$, with
$R$ extended to this interval. Write $w=\mathrm d W_{a,c}/\mathrm d\eta$,
zero outside $[a,c)$, choosing a measurable version throughout. It suffices to have $L\lambda\ge(w-1)_+\eta$.
In particular $w\le1$ suffices for any choice in \eqref{eq:remove}.

\subsection{The two contributions at a marked coordinate}

We multiply all coordinates by $M$. For an upper estimate we can
lower $Ma$ to $A\ge0$ and increase $Mc$ to $C\le M/2$. Each original
graph persists, since every small pair has a large complement.
Boundaries have zero measure. For $A=0$ we only enlarge the domains
of the integrals at a fixed positive mark. Write
\[
 s=Mx_i,\quad T=M-s,\quad q=C-s,\quad g=M-2C .
\]
In these units $\dd\eta=M\dd s/(sT)$ on $[Ma,M/2)$. The other
three entries $y,z,v$ sum to $T$. Relative to $\eta$ the marked
measure on this slice is
\begin{equation}\label{eq:slicenorm}
 \frac{T}{6}\frac{\mathrm dy\,\mathrm dz}{yzv},
\end{equation}
since $4/4!=1/6$. Let $F_s$ and $V_s$ be the contributions of
a star centre and a triangle vertex in the enlarged region, with
their respective multiplicities. Then $w(s)\le F_s+V_s$, where
$w(s)$ denotes the density in the scaled coordinate. When $q\le0$
both contributions vanish.

\subhead{Star centre}
All three other entries are below $q$. Each therefore exceeds
$T-2q=s+g\ge A$. For $q>0$ set $h=3-T/q$. If $h\le0$ the star is
absent. Otherwise multiply \eqref{eq:slicenorm} by two, use
$T=y+z+v$ and set $u_1=1-y/q$, $u_2=1-z/q$. Symmetry gives
\begin{equation}\label{eq:starint}
 F_s=F_*(h):=\int_{\substack{u_1,u_2\ge0\\u_1+u_2\le h}}
 \frac{\mathrm du_1\,\mathrm du_2}{(1-u_1)(1-u_2)} .
\end{equation}
We shall use
\begin{equation}\label{eq:starmajor}
 F_*(h)\le f_*(h):=\frac{3h^2}{6-4h}\qquad(0\le h\le7/9).
\end{equation}
Indeed $F_*'(h)=-2\log(1-h)/(2-h)$. Put
\[
 W(h)=\frac{2-h}{2}(f_*'-F_*')
 =\frac{3h(3-h)(2-h)}{2(3-2h)^2}+\log(1-h).
\]
Then
\[
 W'(h)=\frac{h^2(6h^2-17h+9)}{2(1-h)(3-2h)^3}.
\]
The quadratic decreases through zero on this interval, so the minimum
is at an endpoint. We have $W(0)=0$ and
$W(7/9)=770/507-\log(9/2)>0$, since
$\sum_{j=0}^7(301/200)^j/j!>9/2$ and $301/200<770/507$.
Integration proves \eqref{eq:starmajor}.

\subhead{Triangle vertex}
Let $y,z$ be the neighbours of $s$, with three choices for the
isolated entry $v$. Put $r=y+z$. We have $A\le y,z\le q$ and
$T-C=q+g\le r\le\min(C,2q)$. The endpoints of the $y$ interval
sum to $r$. Integrating $1/(y(r-y))$ and using
$r(T-r)\ge C(T-C)$ on $[T-C,C]$ gives
\begin{equation}\label{eq:trianglemajor}
 V_s\le\frac{T}{C(T-C)}
 \int_{\max(2A,q+g)}^{\min(C,2q)}
 \log\frac{\min(q,r-A)}{\max(A,r-q)}\dd r .
\end{equation}
An empty interval contributes zero.

\subsection{Uniform estimates for the density}

\begin{lemma}\label{lem:density}
Take $M=1000$ and choose
\begin{equation}\label{eq:triples}
 (A,C,H)\in\{(80,490,1),\ (84,496,261/229),\ (92,500,269/227)\}.
\end{equation}
If $Ma\ge A$ and $Mc\le C$, then $w(s)\le H$ for $s<C/2$ and
$w(s)\le1$ for $s\ge C/2$, almost everywhere with respect to $\eta$.
\end{lemma}
\begin{proof}
For $q>0$ the largest possible $h=2-(M-C)/q$ occurs at $s=A$.
The three maxima are $31/41$, $80/103$ and $79/102$, all below $7/9$.

Suppose first that $s\ge C/2$. For $q>0$ we have $2q\le C\le M-C$,
so $h\le0$ and $F_s=0$. For $q\le A$ there is no triangle either.
For $q>A$ split the integral in \eqref{eq:trianglemajor} at $q+A$.
Its first part is at most $(A-g)\log(q/A)$ and the second equals
$\int_A^q\log(q/v)\dd v=q-A-A\log(q/A)$. Thus
\[
 V_s\le\frac{(C+g+q)(q-A)}{C(q+g)}.
\]
The derivative of this expression in $q$ is
$1/C+(A+g)/(q+g)^2>0$. At $q=C/2$ its values in the order of
\eqref{eq:triples} are $4983/5194$, $1927/1984$ and $237/250$.

Now let $A\le s\le C/2$. Here $q+g\ge2A$ and $q+A\le C\le2q$.
Splitting at $q+A$ gives
\[
 \int_{q-A+g}^{q}\log(v/A)\dd v+\int_A^s\log(q/v)\dd v
 \le(s-g)\log(q/A)-\frac{(A-g)^2}{2q}-\frac{(s-A)^2}{s+A}.
\]
In the first term use $\log(1-t/q)\le-t/q$ for $0\le t\le A-g$.
In the second use
$(s-A)\log(q/A)-s\log(s/A)+s-A$ and
$\log(s/A)\ge 2(s-A)/(s+A)$. The tangent to the logarithm at $21/5$
gives
\[
 \log(q/A)\le\frac{109}{250}+\frac{5q}{21A},
 \qquad \sum_{j=0}^6\frac{(359/250)^j}{j!}>\frac{21}{5}.
\]
By \eqref{eq:starmajor} and \eqref{eq:trianglemajor} we have
$F_s+V_s\le R_0$, where
\begin{equation}\label{eq:ratdensity}
 \begin{aligned}
 R_0={}&\frac{3(3q-T)^2}{2q(2T-3q)}\\
 &+\frac{T}{C(T-C)}
 \left((s-g)\left(\frac{109}{250}+\frac{5q}{21A}\right)
       -\frac{(A-g)^2}{2q}-\frac{(s-A)^2}{s+A}\right).
 \end{aligned}
\end{equation}
Here $2T-3q=2(M-C)-q>0$, so the first term stays nonnegative
when the star is absent.

To prove $R_0<H$, substitute $s=(A+xC/2)/(1+x)$ with $x\ge0$ and put
\begin{equation}\label{eq:poly}
 Q=(1+x)^6q(2T-3q)(T-C)(s+A),\qquad P=Q(H-R_0).
\end{equation}
These are polynomials of degree at most six. Each coefficient of $Q$
is positive, as each affine factor is positive at both endpoints.
Put $D_0=q(2T-3q)(T-C)(s+A)$ and write
$D_0(H-R_0)=\sum_{i=0}^6 p_i s^i$ after cancellation. Then
\[
 [x^j]P=\sum_{i=0}^6p_i\sum_{k=0}^{\min(i,j)}
 \binom{i}{k}\binom{6-i}{j-k}A^{i-k}(C/2)^k ,
\]
with out-of-range binomial coefficients zero. The same formula with
$D_0$ gives $[x^j]Q$. Substituting \eqref{eq:ratdensity} in these
two finite sums, the integer
\[
 \min_{0\le j\le6}\left\lfloor
 10^4\frac{[x^j]P}{[x^j]Q}\right\rfloor
\]
takes values $23$, $90$ and $1$ in the order of \eqref{eq:triples}.
The minima occur at $j=6,0,0$, respectively. Hence $P$ is positive
on the nonnegative axis. The leading coefficients give the strict
inequality also at $s=C/2$.
\end{proof}

\begin{lemma}\label{lem:tiny}
For every $0<a<1/3$ and $0<c\le91/200$ we have $w\le1$ almost everywhere.
\end{lemma}
\begin{proof}
Take $M=200$, $C=91$, $A=0$, so $g=18$. On a nonempty star slice
$h=2-109/q\le73/91$. Since $(1-u_1)(1-u_2)\ge1-u_1-u_2$,
\begin{equation}\label{eq:crude}
 F_*(h)\le\int_0^h\frac{r}{1-r}\dd r
 =-\log(1-h)-h\le\log(91/18)-73/91<1 .
\end{equation}
Here \eqref{eq:crude} holds for every $0\le h\le73/91$.
For a triangle we need $18\le s\le73$. Its interval in
\eqref{eq:trianglemajor} has length $\min(s-18,q-18)$, and $r-q\ge18$.
Thus
\[
 V_s\le\frac{T\min(s-18,q-18)}{91(q+18)}\log(q/18).
\]
For $18\le s\le73/2$, $h\le37/73$ and
$F_*(h)\le h^2/(2(1-h))$ when $h>0$. Consequently
\[
 F_s+V_s\le\frac{1369}{5256}+\frac{327}{145}\frac{37}{182}\frac32<1 .
\]
For $73/2\le s\le91/2$ the star is absent and
$V_s\le(309/127)(55/182)(6/5)<1$. For $91/2\le s\le73$ the bound
$(109+q)(q-18)\log(q/18)/(91(q+18))$ increases in $q\ge18$, so
the same estimate at $q=91/2$ suffices. The three logarithmic
bounds used here are $\log(91/18)<7/4$, $\log(73/18)<3/2$ and
$\log(109/36)<6/5$, each by the first five exponential terms.
\end{proof}

\subsection{Choosing the triples to remove}

\begin{lemma}\label{lem:select}
Suppose $0<D\le\min\{B,1/2\}$. If either
\[
 a\ge21/250,\quad 49/100\le c\le62/125,
 \qquad\text{or}\qquad
 a\ge23/250,\quad 62/125\le c<1/2,
\]
then \eqref{eq:nu} can be realized with $\rho=2D$ and bounded
nonnegative density.
\end{lemma}
\begin{proof}
Take $\kappa=\sig_4|_{\calD}$. Use $M=1000$ and the second or third
choice of \eqref{eq:triples}, respectively. Write $c'=Mc$ and let
$C_0$ be $490$ or $496$, respectively, so $C_0\le c'\le C$.
On $I=[Ma,C/2)$ the image $L(\sig_3|_{\calB})$ has density
\begin{equation}\label{eq:ell}
 \ell(s)=\log\frac{c'}{M-s-c'}
 \ge\frac{2(s+2c'-M)}{M-s}
 \ge\frac{2(A+2C_0-M)}{M-A}=H-1>0
\end{equation}
relative to $\eta$. Indeed, after marking $s$, the next entry ranges
from $M-s-c'$ to $c'$. The lower cutoff is automatic as
$M-s-c'\ge250\ge s$. The integral of $(M-s)/(2t(M-s-t))$
over this interval gives the logarithm. The first inequality follows
from $\log u\ge2(u-1)/(u+1)$ for $u\ge1$.

A triple in $\calB$ has at most one scaled entry in $I$, since two would
leave a third above $M-C\ge c'$. On $\calB$ define
\begin{equation}\label{eq:select}
 \frac{\mathrm d\lambda_0}{\mathrm d\sig_3}(x)
 =\sum_{i:\,Mx_i\in I}\frac{(w(Mx_i)-1)_+}{\ell(Mx_i)} .
\end{equation}
Lemma~\ref{lem:density} and \eqref{eq:ell} bound this density by one
almost everywhere.
By uniqueness of the mark, $L\lambda_0$ on $I$ equals
$(w-1)_+\eta$. Outside $I$ the latter measure vanishes. Also $H<3/2$
gives
\[
 \lambda_0(\calB)=\int(w-1)_+\dd\eta
 \le\tfrac13\int w\dd\eta\le D ,
\]
since a star contributes two and a triangle three in \eqref{eq:W}.
As $B\ge D$, add to $\lambda_0$ a constant fraction of
$\sig_3|_{\calB}-\lambda_0$ to reach mass $D$ if necessary.
The resulting $\lambda$ satisfies \eqref{eq:remove}. Now
\eqref{eq:betabound} gives $\beta\ge-\eta$, whence $\sig_2+R\beta\ge0$.
Boundedness follows from the projection argument in
Section~\ref{sec:balance}.
\end{proof}

\section{Integrals for the four-factor mass}\label{sec:volumes}

The star and triangle decomposition also gives an integral formula
for $D$. We shall use it on the rectangle
\begin{equation}\label{eq:wide}
 \frac{2}{25}\le a\le\frac{1}{10},\qquad
 \frac{59}{125}\le c\le\frac12 .
\end{equation}
Here and below $D(a,1/2)$ denotes the limit from the left.
Dominated convergence applies because $a$ is bounded away from zero
and the faces on which a subsum is $1/2$ are null.

For $0\le z<1$ define
\begin{equation}\label{eq:J}
 J_\pm(z)=4\int_0^z\frac{\ath t}{1\mp t}\dd t,\qquad
 \ath t=\frac12\log\frac{1+t}{1-t}.
\end{equation}
For $p,q\notin[l,u]$ write
\[
 \Lop(P;p,q;l,u)=\frac12\int_l^u P(z)
            \left(\frac1{p-z}-\frac1{q-z}\right)\dd z .
\]
Throughout the rectangle \eqref{eq:wide} set
\begin{equation}\label{eq:substitutions}
\begin{aligned}
 p&=\frac{3c-1}{1-c},& q&=\frac{2-3c}{c},&
 d&=\frac{1-3a}{1-a},\\
 S&=\frac{3c-1-2a}{1-c},& U&=\frac{c-2a}{c},&
 V&=\frac{1-c-3a}{1-c-a}.
\end{aligned}
\end{equation}
In particular $0<S<p\le1$ and $0<V<U<d<1$.

\begin{lemma}[Star and triangle integrals]\label{lem:three}
On the rectangle \eqref{eq:wide},
\begin{equation}\label{eq:Dformula}
 \begin{split}
 D(a,c)={}&\Lop(J_-;p,-3;0,S)\\
          &+\Lop(J_+;3,-q;0,U)
           +\Lop(J_+;d,3;V,U).
 \end{split}
\end{equation}
All three kernels in parentheses in the definition of $\Lop$ are positive on the respective integration intervals.
\end{lemma}

\begin{proof}
Return to the original scale $M=1$. A star has a unique centre. A triangle has a unique isolated vertex. Mark that unique vertex, of value $s$, in each case. The other three coordinates $y_1,y_2,y_3$ sum to $T=1-s$. The differential before integrating those coordinates is
\[
 \frac{\mathrm ds}{6s}\frac{\mathrm dy_1\,\mathrm dy_2}{y_1y_2y_3}.
\]
Use $T=y_1+y_2+y_3$ and symmetry. This leaves $\mathrm ds/(2sT)$ times the integral of $1/(y_1y_2)$ in the other two coordinates.

For a star all three $y_i<c-s$. Each is greater than $1-2c+s\ge a$. The admissible range is $a\le s<(3c-1)/2$. Setting $y_i=(c-s)(1-v_i)$ gives the integral $F_*(h)$ of \eqref{eq:starint}, where $h=3-T/(c-s)$. Now
\[
 z=\frac{h}{2-h}=\frac{3c-1-2s}{1-c},\qquad F_*(h)=J_-(z).
\]
The last identity follows by differentiation, using the derivative after \eqref{eq:starmajor}. The image of the differential $\mathrm ds/(2sT)$, with endpoints reversed, gives the first term of \eqref{eq:Dformula}.

For a triangle all $y_i>\max(a,T-c)=:b_0$ up to null faces. These conditions imply $y_i<c$ since each pair of the three has sum below $c$. Conversely they impose exactly the small triangle edges and the three large pairs containing the isolated vertex. On \eqref{eq:wide} we have $1-2c<a<c/2$, $3a<1-c$ and $a<1-3c/2$. Thus
$1-3c/2<1-c-a<c$, and the condition $T>3b_0$ is equivalent to
$s>1-3c/2$ for $s<c$. This gives $1-3c/2<s<c$ for the isolated vertex. Put $y_i=b_0(1+v_i)$, $k=T/b_0-3$. The resulting integral is
\[
 \int_{\substack{v_1,v_2\ge0\\v_1+v_2\le k}}
 \frac{\mathrm dv_1\mathrm dv_2}{(1+v_1)(1+v_2)}
 =J_+\left(\frac{k}{2+k}\right).
\]
Indeed its derivative with respect to $k$ is $2\log(1+k)/(2+k)$ and it vanishes at zero. Set $z=k/(2+k)$. On $1-3c/2\le s\le1-c-a$ we have $b_0=T-c$, so
$z=(2s-2+3c)/c$ increases from $0$ to $U$.
On $1-c-a\le s\le c$ we have $b_0=a$, so
$z=(1-s-3a)/(1-s-a)$ decreases from $U$ to $V$.
Substitute in $\mathrm ds/(2sT)$ to obtain the second and third terms.
\end{proof}

\subsection{Polynomial bounds for the integrals}

For general sieve integrals on polytopes, including integrals arising in
the work of Ford and Maynard, see Drappeau and Mounier~\cite[Sections~2.4
and~2.5.2]{DM}. We bound all three terms of \eqref{eq:Dformula} by integrating
polynomials. At rational endpoints the resulting comparisons use
only rational arithmetic.\footnote{The finite comparisons in
Sections~\ref{sec:positive}--\ref{sec:five} follow by clearing positive
denominators in the displayed polynomial bounds and recurrences.}

For $j\ge2$ put
\begin{equation}\label{eq:coeff}
 C_j=\frac4j\sum_{\substack{1\le i<j\\ i\ \mathrm{odd}}}\frac1i,
 \qquad P_n(z)=\sum_{j=2}^n C_jz^j .
\end{equation}
Expanding \eqref{eq:J} gives $J_\pm(z)=\sum_{j\ge2}C_j(\pm z)^j$.
The coefficients are nonincreasing, since the inner sum is at least one
and increases by at most $1/j$ at the next index. The alternating series
estimate and a geometric majorant give
\begin{align}
 P_{13}(-z)&\le J_-(z)\le P_{14}(-z) &&(0\le z\le S),\label{eq:starP}\\
 P_{14}(z)&\le J_+(z)\le P_{14}(z)+\frac{C_{15}z^{15}}{1-U}
 &&(0\le z\le U).\label{eq:triP}
\end{align}
All four polynomials are nonnegative on the indicated intervals.
For $P_{13}(-z)$ this follows by pairing successive even and odd terms.

For $[l,u]$ write $m=(l+u)/2$, $h=(u-l)/2$. For each pole $e$ put
\[
 G_e(z)=\sum_{r=0}^{13}\frac{(z-m)^r}{(e-m)^{r+1}},\qquad
 K_{e,f}(z)=\frac1{e-z}-\frac1{f-z}.
\]
For the polynomial estimates only, impose the additional condition
$3c-1\le6a$ on \eqref{eq:wide}. Then on each of the three intervals
of \eqref{eq:Dformula} one has
\begin{equation}\label{eq:kernel}
 (1-2^{-14})K_{e,f}(z)\le G_e(z)-G_f(z)\le K_{e,f}(z).
\end{equation}
Indeed,
\[
 \frac1{e-z}-G_e(z)=\frac1{e-z}
                 \left(\frac{z-m}{e-m}\right)^{14}.
\]
On the first two intervals the poles lie on opposite sides. For
the first pole,
\[
 \frac{S}{2p-S}=\frac{3c-1-2a}{3c-1+2a}\le\frac12 .
\]
The other three ratios $h/|e-m|$ or $h/|f-m|$ are below $1/2$
since $S,U<1$ and $q\ge1$. On the third interval the poles $d,3$
lie on the right, and the error from $d$ dominates that from $3$.
Putting $y=2c/(1-a)-1$ gives $0<y\le1/9$ and
\[
 \frac{h}{d-m}=\frac{U-V}{2d-U-V}=\frac{2y}{1+y^2}
 \le\frac9{41}<\frac14 .
\]
Since $1/(d-z)<2K_{d,3}(z)$, this proves \eqref{eq:kernel}.

Let $\mathcal I(P;e,f;l,u)$ denote $\Lop(P;e,f;l,u)$ with $K_{e,f}$
replaced by $G_e-G_f$. Write $D^-$ and $D^+$ for the sums in
\eqref{eq:Dformula} with $\mathcal I$ in place of $\Lop$ and with
the lower and upper polynomials of \eqref{eq:starP}--\eqref{eq:triP},
respectively. Thus
\begin{equation}\label{eq:sandwich}
 D^-\le D\le\frac{16384}{16383}D^+ .
\end{equation}
All endpoint comparisons can be made with the following finite sum.
Set $w_e=h/(e-m)$. Substituting $z=m+hy$ and integrating even powers
of $y$ gives
\begin{equation}\label{eq:direct}
 \mathcal I(z^j;e,f;l,u)=
 \sum_{i=0}^j\binom ji m^{j-i}h^i
 \sum_{\substack{0\le k\le13\\ i+k\ \mathrm{even}}}
 \frac{w_e^{k+1}-w_f^{k+1}}{i+k+1}.
\end{equation}
An equivalent short recurrence follows by putting
\[
 R_j(e)=\tfrac12\int_l^u z^jG_e(z)\dd z,\qquad
 M_j=\tfrac12\int_l^u z^j\left(\frac{z-m}{h}\right)^{14}\dd z .
\]
Here $M_0=h/15$, $R_0(e)=\sum_{i=0}^6 w_e^{2i+1}/(2i+1)$, and
$\mathcal I(z^j;e,f;l,u)=R_j(e)-R_j(f)$. For $j\ge1$,
\begin{equation}\label{eq:shortrec}
 \begin{aligned}
 (j+15)M_j&=\tfrac h2(u^j+l^j)+jmM_{j-1},\\
 R_j(e)&=eR_{j-1}(e)-\frac{u^j-l^j}{2j}+w_e^{14}M_{j-1}.
 \end{aligned}
\end{equation}
Integrate the derivative of $z^j(z-m)^{15}$ for the first line, and
use $(e-z)G_e(z)=1-((z-m)/(e-m))^{14}$ for the second.

\begin{lemma}\label{lem:corners}
The following comparisons hold.
\begin{align}
 D(2/25,4863/10000)&<\tfrac12<D(2/25,4864/10000),\label{eq:corners}\\
 D(21/250,4891/10000)&<\tfrac12<D(21/250,4892/10000),\label{eq:signedcorners}\\
 D(1/10,1/2)&<\tfrac12<D(23/250,62/125).\label{eq:highcorners}
\end{align}
\end{lemma}
\begin{proof}
All six points satisfy $3c-1\le6a$. We give the integer comparisons
for the three terms of \eqref{eq:Dformula} in order. In each case use
\eqref{eq:direct} and clear the positive denominators. For example,
at $(2/25,4863/10000)$ the first upper bound is
\[
 10^4\sum_{j=2}^{14}(-1)^j C_j\bigl(R_j(4589/5137)-R_j(-3)\bigr)
 <1374,\qquad m=h=\frac{2989}{10274}.
\]
At this point $10^4D^+<1374+1737+1886=4997$. At the other endpoint
of \eqref{eq:corners} one obtains $10^4D^->1377+1737+1890=5004$.

For the fixed cutoff $21/250$, the corresponding comparisons at
the two endpoints in \eqref{eq:signedcorners} are
$10^4D^+<1349+1617+2029=4995$ and
$10^4D^->1352+1616+2033=5001$.

Finally the left side of \eqref{eq:highcorners} gives
$10^4D^+<1260+1212+2213=4685$, while the right side gives
$10^4D^->1357+1414+2261=5032$. All three upper bounds suffice
since $4997\cdot16384<5000\cdot16383$. Now apply \eqref{eq:sandwich}.
\end{proof}

\section{The active constraint and the transition}\label{sec:transition}

Both $B$ and $D$ are nonincreasing in $a$ and nondecreasing in $c$.
Both are continuous for $a>0$ in the parameter domain, by dominated
convergence away from the finitely many boundary hyperplanes.
We first compare the two masses by merging a small pair of a quadruple.

\begin{proposition}\label{prop:compare}
For $2/25\le a<1/3$ and $0<c<1/2$ one has
\begin{equation}\label{eq:compare}
 B(a,c)\ge\min\{D(a,c),1/2\}.
\end{equation}
This implies the second equality in \eqref{eq:exactfour}.
\end{proposition}

\begin{proof}
Merging a small pair into an entry $w$ maps a point of $\calD$ into
$\calB$. Each quadruple is counted three times. Conversely, for a triple
$x\in\calB$ let $H_i(x)$ be the integral of $w/(t(w-t))$ over
$a\le t\le w/2$ for which splitting $w=x_i$ into $t,w-t$ gives a point
of $\calD$. An empty integral is zero. Then
\begin{equation}\label{eq:merge}
 3D=\int_{\calB}\sum_{i=1}^3 H_i(x)\dd\sig_3(x).
\end{equation}
Indeed, the ratio of the factors for a marked pair and a marked
singleton is $(6/4!)/(3/3!)=1/2$. The substitution $w=t+(w-t)$
has unit Jacobian, and symmetry restricts the inner integral to the
lower half, cancelling the factor $1/2$.

\subhead{Larger lower cutoffs}
Dropping the gap conditions on the split gives
\begin{equation}\label{eq:split}
 H_i(x)\le \phi_a(w):=
 \begin{cases}
  \log((w-a)/a),&w>2a,\\
  0,&a\le w\le 2a .
 \end{cases}
\end{equation}
Since $\log v\le v/e$ for $v>0$, we have $3D\le (1-3a)B/(ea)$.
Thus $D\le B$ for $a\ge9/100$, using $e>73/27$.

\subhead{Wider gaps}
Let $a_0=2/25$, $c_0=91/200$ and suppose $c\le c_0$.
For an upper bound on $H_i$ we may allow splits at $a_0,c_0$.
Write the entries of the triple as $x\ge y\ge z$.
Then $x\le c_0$ and $z\ge 1-2c_0=9/100$.

For a split of $w$, let $m$ be the larger remaining entry. The interval
$[c_0-m,1-c_0-m]$ is forbidden for $t$. Its left endpoint is at most
$w/2-9/200$ since $m\ge(1-w)/2$. Its length is $9/100$.
For $w>2a_0$ its intersection with $[a_0,w/2]$ therefore has length at least
\begin{equation}\label{eq:lost}
 \min\left\{\frac w2-a_0,\frac{93}{200}-m,\frac9{200}\right\}.
\end{equation}
Since $t(w-t)\le w^2/4$, excluding an interval of length $\delta$
subtracts at least $4\delta/w$ from $\phi_{a_0}(w)$.

If $z<2a_0$, only $x,y$ can split, and $y\ge1-c_0-2a_0$.
For each of these two entries the excluded length is at least $1/100$. Hence
\[
 \sum_iH_i\le2\log(75/16)-\frac{2}{25c_0}<3 .
\]
If $z\ge2a_0$, then $y\le(1-2a_0)/2=21/50$. Splitting $x$
loses length at least $9/200$. If also $x\le21/50$, then $y\ge29/100$,
so splitting $y$ loses the same length. By the arithmetic-geometric
mean inequality,
\[
 \sum_iH_i\le3\log(19/6)-\frac9{25c_0}<3 .
\]
If $x>21/50$, bound $(y-a_0)(z-a_0)$ by $(1-x-2a_0)^2/4$.
The product $(x-a_0)(1-x-2a_0)^2$ decreases for $x>1/3$ in this range.
Evaluating at $21/50$ yields
\[
 \sum_iH_i\le\log\left(\frac{17}{4}\left(\frac{21}{8}\right)^2\right)
                 -\frac9{50c_0}<3 .
\]
The logarithms in the last three comparisons are less than $31/20,7/6$
and $339/100$, respectively, by the first nine terms of the exponential
series. Thus \eqref{eq:merge} gives $D\le B$ for $c\le c_0$.

\subhead{The remaining range}
Suppose $a_0\le a\le9/100$ and $c\ge c_0$. Write $b(c)=B(9/100,c)$.
At $c_0$ the lower cutoff is automatic. Multiplying the triple
integrand by the sum of its coordinates and setting $x_i=c_0(1-v_i)$
as in \eqref{eq:starint} gives
\[
 b(c_0)=\tfrac12 F_*(3-1/c_0)=\tfrac12 J_-(73/109)
 \ge \tfrac12 P_{11}(-73/109)>\frac{339}{1000}.
\]
Here we use the alternating series for $J_-$ with coefficients \eqref{eq:coeff}.
On the face $x_1=c$ with $c_0<c\le481/1000$, the other entries
range from $9/100$ to $91/100-c<c$. Thus both automatically meet
the upper cutoff. Differentiating over the three boundary faces gives
\begin{equation}\label{eq:tripleder}
 b'(c)=\frac{1}{2c}\int_{9/100}^{91/100-c}\frac{\mathrm dt}{t(1-c-t)}
 =\frac{\log((91/100-c)/(9/100))}{c(1-c)}
 \ge4\log(143/30)>\frac{31}{5}.
\end{equation}
For the last step use
$8\sum_{j=0}^3(113/173)^{2j+1}/(2j+1)>31/5$.
Consequently
\begin{equation}\label{eq:triplelower}
 b(59/125)>\frac{444}{1000},\qquad b(481/1000)>\frac12 .
\end{equation}

For $c_0\le c\le59/125$, monotonicity bounds $D(a,c)$ by
$D(a_0,59/125)$. At this endpoint $(S,U,V)=(16/33,39/59,9/14)$.
Using \eqref{eq:direct} for the three upper polynomials gives
$10^4D^+<866+1572+860=3298$. By \eqref{eq:sandwich},
$D(a,c)<331/1000<b(c_0)$.

For $59/125\le c\le481/1000$ the upper endpoint with $a=a_0$ has
$(S,U,V)=(283/519,321/481,279/439)$. Now \eqref{eq:direct} gives
$10^4D^+<1166+1675+1506=4347$. Thus $D(a,c)<436/1000<b(59/125)$.
For $c\ge481/1000$ we already have $B(a,c)\ge b(c)>1/2$.
This proves \eqref{eq:compare}.
\end{proof}

\subsection{Attainment and the transition to zero}

We shall use the following observation. If a perturbation at cutoff
$t$ is admissible and preserves the required integrals, it extends by
zero to any smaller cutoff $a$. Indeed, the measures $\sig_k$ agree
on the old region, and no further point contributes to the change
of any integral. The new density is one on the added region, so
boundedness is preserved.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
The identity \eqref{eq:pair} and the lower bound follow from
Lemma~\ref{lem:balance}. Proposition~\ref{prop:compare} shows that
$\rho=\min\{1,2D\}$ is the right side of \eqref{eq:cap}. For $D=0$
take $\nu=\sig$. If $c\le49/100$, take proportional restrictions in
\eqref{eq:remove}. The first case of Lemma~\ref{lem:density} and
\eqref{eq:betabound} give $\beta\ge-\eta$, so \eqref{eq:nu} attains
the bound.

It remains to consider $49/100<c<1/2$. First assume $0<D\le1/2$. When $c\le62/125$,
monotonicity and \eqref{eq:signedcorners} imply $a>21/250$. When
$c\ge62/125$, \eqref{eq:highcorners} gives $a>23/250$. In both
cases $B\ge D$ by \eqref{eq:compare}, so Lemma~\ref{lem:select}
applies.

If $D>1/2$, continuity in the cutoff and $D(1/4,c)=0$
give $t\in(a,1/4)$ with $D(t,c)=1/2$. The construction at $t$
removes the whole atom. Extend its perturbation by zero to $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
On the rectangle \eqref{eq:wide} with $c<1/2$, the strict inequalities
determining the integration ranges in Lemma~\ref{lem:three} persist
locally. Rescaling the intervals in \eqref{eq:Dformula} to $[0,1]$
keeps the poles separated from the integration paths. Both the star
and triangle contributions are therefore real analytic.

Put $h(s,c)=3-(1-s)/(c-s)$ and $b=(3c-1)/2$. The star contribution is
\begin{equation}\label{eq:starcontrib}
 D_{\mathrm s}(a,c)=\int_a^b\frac{F_*(h(s,c))}{2s(1-s)}\dd s
 \qquad (a<b).
\end{equation}
In fact this formula holds whenever $0<a<b$, $c<1/2$, by the star
argument of Lemma~\ref{lem:three}. The contribution is zero for $a\ge b$.
Since $h(b,c)=0$ and $F_*(0)=0$, differentiation for $a<b$ gives
\[
 \partial_aD_{\mathrm s}=-\frac{F_*(h(a,c))}{2a(1-a)}<0,\qquad
 \partial_cD_{\mathrm s}=\int_a^b\frac{F_*'(h(s,c))}{2s(c-s)^2}\dd s>0 .
\]
Here $0<h(s,c)<1$ for $a\le s<b$. Decreasing $a$ or increasing $c$
preserves every triangle, since each small pair remains small and its
complement remains large. Hence $\partial_aD<0<\partial_cD$ throughout
the indicated rectangle away from $c=1/2$.

Equation~\eqref{eq:corners} and strict increase in $c$ give the root
$c_\dagger$ in \eqref{eq:parameters}. Outside the bracket, monotonicity
precludes another root. For $c_\dagger\le c<1/2$ we have
\[
 D(2/25,c)\ge\tfrac12,\qquad
 D(1/10,c)\le D(1/10,1/2)<\tfrac12
\]
by \eqref{eq:highcorners}. Strict decrease in $a$ gives the root
$a_*(c)$. The same strict decrease holds locally across $a=2/25$,
so monotonicity precludes additional roots even at $c=c_\dagger$.
The analytic implicit function theorem gives the extension and
$a_*'(c)=-\partial_cD/\partial_aD>0$ at the root.

Theorem~\ref{thm:four} proves \eqref{eq:curve} for $a\ge2/25$.
For $a<2/25$ extend by zero the perturbation at $2/25$, where the
atom is completely removed. Since $D(a,c)\ge1/2$, this proves
\eqref{eq:curve} with attainment, and \eqref{eq:iff} follows.
\end{proof}

\subsection{When the triple mass determines the minimum}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
If $c\le1/3$ then $B=0$ and \eqref{eq:cap} fixes the minimum at one.
Suppose $1/3<c\le91/200$. Every triple with all entries below $c$
has each entry greater than $1-2c\ge9/100$. Multiplying its reference
density by the sum of its coordinates and setting $x_i=c(1-v_i)$ gives
\begin{equation}\label{eq:ball}
 B(a,c)\le B_0(c):=\tfrac12 F_*(3-1/c)<\tfrac12 ,
\end{equation}
with equality in the first comparison for $a\le2/25$. The strict
bound follows from \eqref{eq:crude}. By Lemma~\ref{lem:tiny},
$\beta\ge-\eta$ for proportional restrictions of mass $\min(B,D)$
in \eqref{eq:remove}. Thus \eqref{eq:nu} and \eqref{eq:cap} give
\eqref{eq:small}, with the reference measure used if $BD=0$.

Now restrict to $a\le2/25$. In a triangle each vertex exceeds $1-2c$,
since the opposite pair has sum below $c$ and the isolated entry
is also below $c$. The isolated entry exceeds $1-3c/2$ by adding the
edge inequalities. Hence the triangle contribution $D_{\triangle}(c)$
is independent of $a$. It vanishes when $c\le2/5$. At $a=2/25$,
the strict bounds $\sum_i H_i<3$ in the proof of
Proposition~\ref{prop:compare} give $D<B_0(c)$, since $B_0(c)>0$.
By \eqref{eq:starcontrib} the star contribution decreases strictly
up to $a=b=(3c-1)/2$ and tends to infinity as $a\downarrow0$,
since $F_*(3-1/c)>0$. Thus $D=B$ at a unique
$a_B(c)\in(0,\min\{b,2/25\})$. The inequalities on its two sides
follow from the same argument and \eqref{eq:compare}.

For $2/5<c\le91/200$ the isolated entry ranges from $1-3c/2$ to $c$, and the
lower limit for the other three entries is $T-c>1-2c>a$.
As in the first triangle integral of Lemma~\ref{lem:three},
put $z=(2s-2+3c)/c$ for the isolated entry $s$. Its endpoints
give $0$ and $5-2/c$, respectively. Hence
\[
 D_{\triangle}(c)=\Lop(J_+;3,-q;0,z_c),\qquad
 q=(2-3c)/c,\qquad z_c=5-2/c .
\]
This expression is analytic to the right of $2/5$ and extends
analytically across that endpoint. Since $J_+(z)=2z^2+O(z^3)$ and
$q=2$ at $c=2/5$, its right-hand expansion is
\begin{equation}\label{eq:cubic}
 D_{\triangle}(c)=\frac5{18}z_c^3+O(z_c^4)
 \qquad(c\downarrow2/5).
\end{equation}
Indeed the kernel at $z=0$, $c=2/5$ is $1/3+1/2=5/6$.
Since $z_c$ has a simple zero, the two branches of
$D_{\triangle}$ agree to order two and differ at order three.
Put $G(a,c)=B_0(c)-D_{\mathrm s}(a,c)$. This is analytic near each
crossing, with $G_a>0$. Apply the analytic implicit function theorem
separately to the two branches of $G(a_B(c),c)=D_{\triangle}(c)$.
The first two derivatives of $a_B$ agree at $2/5$. In the third
derivative all terms on the left agree except $G_a a_B'''$, so the
jump in $a_B'''$ is the nonzero jump in $D_{\triangle}'''$ divided by $G_a$.
\end{proof}

\subhead{An explicit example}
Take $c=9/20$, so $b=7/40$. We have
$B_0(c)=F_*(7/9)/2<3/8$ by \eqref{eq:crude} and
$\log(9/2)<301/200$. The integrand in \eqref{eq:starint} is
log-convex. Its average is at least its value at the centroid, so
$F_*(h)\ge h^2/(2(1-h/3)^2)$. Thus for $0<a<b$,
\begin{equation}\label{eq:example}
 \begin{aligned}
 D(a,c)&\ge9\int_a^b\frac{(b-s)^2}{s(1-s)^3}\dd s\\
 &\ge9b^2\left(\log\frac ba-\frac32+\frac{2a}b-\frac{a^2}{2b^2}\right).
 \end{aligned}
\end{equation}
For $a=1/200$, $\log35>7/2$ since $e\le5/2+(1/6)/(1-1/4)<11/4$ and
$(11/4)^7<35^2$. Hence $D>18b^2=441/800>1/2$, whereas
$\pmin_4=1-2B>1/4$. Even at $a=1/100$ we still have $D>B$.
Indeed $e^{11/4}<(11/4)^3/(5/4)<35/2$ since $e^{1/4}>5/4$,
and \eqref{eq:example} gives $D>60093/160000>3/8$.

\section{A signed singleton count}\label{sec:scalar}

Let $a\le b<1$ and write $B_b(x)=\#\{i:x_i\le b\}$. We now allow
changes on every layer, with no restriction on subsums.
Among finite nonnegative symmetric measures $\nu\ll\sig$ satisfying
\begin{equation}\label{eq:moments}
 \Delta 1=\Delta\mu=\Delta B_b=\Delta(\mu B_b)=0
\end{equation}
let $\pmin_{\mathrm m}(a,b)$ be the infimum of $\nu(\Si_1)$.
The four conditions prescribe the mass and the first moment of $B_b$
separately on the odd and even layers. The case $r=2$ of the following
bound uses the Kuhn weight $1-B_b/2$ of
\cite[Example~3.4(ii)]{MZ}, with the upper endpoint included.

\begin{theorem}[Exact four-moment minimum]\label{thm:scalar}
Let $O$ and $M_b$ be the mass and the integral of $B_b$ on the odd layers of $\sig$, respectively. Put
\begin{equation}\label{eq:r}
 r=r(a,b)=
 \begin{cases}
 0 & b<1/3,\\
 1 & 1/3\le b<(1-a)/2,\\
 2 & (1-a)/2\le b<1-2a,\\
 3 & 1-2a\le b<1 .
 \end{cases}
\end{equation}
Then
\begin{equation}\label{eq:scalar}
 \pmin_{\mathrm m}(a,b)=
 \begin{cases}
 0 & r=0,\\
 [O-M_b/r]_+ & r\ge1 .
 \end{cases}
\end{equation}
The infimum is attained by a bounded density. For $r\ge1$ the corresponding pointwise lower bound is
\begin{equation}\label{eq:detector}
 G_{a,b}=\frac{1-\mu}{2}\left(1-\frac{B_b}{r}\right)\le P_1.
\end{equation}
\end{theorem}

\begin{proof}
We first find the least possible $B_b$ on the odd layers $k\ge3$.
When $b\ge1/3$, at most two coordinates can exceed $b$.
When $b\ge(1-a)/2$, two such coordinates together with another coordinate would have sum greater than one. When $b\ge 1-2a$, no coordinate on these layers can exceed $b$.
These observations give the respective lower bounds $1,2,3$.

Each minimum occurs on a relatively open set of triples. For $r=0$ choose a neighbourhood of $(1/3,1/3,1/3)$. For $r=1$ take one coordinate just above $a$ and split the remainder nearly equally between the other two. For $r=2$ take two coordinates just above $a$. For $r=3$ the entire triple layer qualifies up to null faces. Symmetrize such a region and let $\lambda_r$ be its normalized restriction of $\sig_3$.

The conditions \eqref{eq:moments} fix the mass and first moment of $B_b$ separately on each parity class. Keep the even layers unchanged. When $r=0$ replace the prime atom by $\lambda_0$. Otherwise $B_b=0$ on the atom and $B_b\ge r$ on the other odd layers, proving \eqref{eq:detector} and the lower bound in \eqref{eq:scalar}.

Suppose now that $r\ge1$. If $M_b\le rO$, take the new odd measure to be
\[
 (O-M_b/r)\delta_{(1)}+(M_b/r)\lambda_r.
\]
If $M_b>rO$, let $\lambda_*$ be the reference measure on odd composite layers normalized to mass one. Its mean $M_b/(O-1)$ exceeds $M_b/O>r$. A convex combination of $\lambda_r$ and $\lambda_*$ with mean $M_b/O$, multiplied by $O$, has the required moments and zero prime mass. All these constructions have bounded densities for each fixed pair of parameters.
\end{proof}

\begin{corollary}[Stability]\label{cor:stability}
For $r\ge1$ and any finite nonnegative measure on the layers, without assuming \eqref{eq:moments},
\begin{equation}\label{eq:stability}
 \nu(\Si_1)\ge O-\frac{M_b}{r}
 +\frac{\Delta 1-\Delta\mu}{2}
 -\frac{\Delta B_b-\Delta(\mu B_b)}{2r}.
\end{equation}
\end{corollary}
\begin{proof}
Integrate \eqref{eq:detector} against $\nu$ and separate the reference part.
\end{proof}

\subsection{The two parity sums}\label{sec:delay}

Let $T_k(u)$ denote the mass in \eqref{eq:reference} with cutoff $1/u$, set to zero for $u<k$, and let $T_1(u)=\ind_{\{u\ge1\}}$. For $k\ge2$ and $u\ge k$,
\begin{equation}\label{eq:rec}
 T_k(u)=\int_{k-1}^{u-1}T_{k-1}(v)\,\frac{\mathrm dv}{v}.
\end{equation}
Indeed, multiply the integrand by $\sum_i x_i=1$. By symmetry the $k$ resulting integrals agree. Fix $x_1=x$ and rescale the other $k-1$ coordinates by $1-x$. The remaining differential is $\mathrm dx/(1-x)$, giving \eqref{eq:rec} with $v=u(1-x)$.

Define
\[
 H(u)=\sum_kT_k(u),\qquad F(u)=\sum_k(-1)^{k-1}T_k(u),\qquad
 \omega(u)=H(u)/u\quad(u\ge1).
\]
Both $H$ and $F$ equal one on $[1,2]$. For $u>2$ they satisfy
\begin{equation}\label{eq:delay}
 H'(u)=\frac{H(u-1)}{u-1},\qquad
 F'(u)=-\frac{F(u-1)}{u-1}.
\end{equation}
The recurrence agrees with $T_k(u)=P_{k-1}(u-1)$ in the notation
of Broadhurst and Ohlmeyer~\cite[(6) and the following paragraph]{BO}. Thus $\omega$ is Buchstab's function and $F(u)$ is Dickman's function at $u-1$. We need only \eqref{eq:delay}. In particular $F>0$ for $u\ge1$, since for $u\ge2$
\[
 (u-1)F(u)=\int_{u-1}^u F(v)\dd v
\]
by differentiation and equality at $2$. A first zero would contradict this identity.

For $t\ge1$ put $W_\pm(t)=(H(t)\pm F(t))/t$, and set $W_\pm(t)=0$
for $t<1$. These are the linear sieve functions up to normalization
on $[1,\infty)$, with the shift in the Dickman argument as in
\cite[Section~5, pp.~225--227]{JR} and \cite[proof of Lemma~2.2]{Fan}.
We include the short comparison needed here.

\begin{lemma}\label{lem:mark}
For $u=1/a$ one has
\begin{equation}\label{eq:mark}
 O=\frac u2 W_+(u),\qquad
 M_b=\frac u2\int_a^b W_-(u(1-x))\,\frac{\mathrm dx}{x}.
\end{equation}
In particular
\begin{equation}\label{eq:est}
 M_b\le O\log(b/a),\qquad O>\frac{7}{25a}.
\end{equation}
\end{lemma}
\begin{proof}
An odd composite layer with one coordinate $x$ marked leaves an even
number of unmarked coordinates. The $k$ choices of the mark cancel
the factor $k$ in $k!$. Rescaling the remaining coordinates by $1-x$
gives the factor $1/(1-x)$. Their total even mass is
$(H(u(1-x))-F(u(1-x)))/2$, proving \eqref{eq:mark}.

On $[1,2]$ one has $W_+(t)=2/t$ and $W_-(t)=0$. For $t>2$,
\begin{equation}\label{eq:linear}
 tW_\pm'(t)=W_\mp(t-1)-W_\pm(t).
\end{equation}
We have $W_+>W_-$ on $[1,\infty)$ since $F>0$.
The derivatives are continuous on $(2,\infty)$ by \eqref{eq:linear}.
On $[1,2]$ the first function decreases and the second is constant.
Immediately to the right of two, $W_+'<0<W_-'$. At a first failure
of these strict inequalities one would have
\[
 W_-(t-1)\le W_-(t)<W_+(t)\le W_+(t-1),
\]
contrary to \eqref{eq:linear}. Hence $W_+$ decreases and $W_-$ is
nondecreasing on $[1,\infty)$. In particular $W_-(s)\le W_+(u)$
for every $s\ge0$, which gives the first bound in \eqref{eq:est}.

For the second bound it suffices to estimate $W_-(5)$.
By \eqref{eq:rec},
\begin{equation}\label{eq:jensen}
 \frac52 W_-(5)=T_2(5)+T_4(5)=
 \log4+\int_{0<t_1<t_2<t_3<1}
 \frac{\mathrm dt_1\mathrm dt_2\mathrm dt_3}
 {(1+t_1)(2+t_2)(3+t_3)} .
\end{equation}
The integrand is log-convex and hence convex. The simplex has volume
$1/6$ and centroid $(1/4,1/2,3/4)$. Jensen's inequality bounds the
integral below by $1/(6\cdot(5/4)(5/2)(15/4))=16/1125$.
Since $\log4=4\ath(1/3)>1684/1215$, we obtain
\[
 \frac52 W_-(5)>\frac{1684}{1215}+\frac{16}{1125}
 =\frac75+\frac{7}{30375}.
\]
The comparison $W_+(u)\ge W_-(5)>14/25$ proves the assertion.
\end{proof}

\begin{theorem}\label{thm:uniform}
For $r\ge1$ one has
\begin{equation}\label{eq:general}
 \pmin_{\mathrm m}(a,b)\ge O\left[1-\frac{\log(b/a)}{r}\right]_+ .
\end{equation}
In the range
\begin{equation}\label{eq:strip}
 \frac{21}{250}\le a\le\frac19,\qquad
 \frac{1-a}{2}\le b\le\frac{1-a}{2}+\frac a{420},
\end{equation}
one has
\begin{equation}\label{eq:half}
 \pmin_{\mathrm m}(a,b)=O-\frac{M_b}{2}>\frac{50}{99}.
\end{equation}
\end{theorem}
\begin{proof}
Equation~\eqref{eq:general} follows from Theorem~\ref{thm:scalar}
and Lemma~\ref{lem:mark}. Put $\ell=\log(b/a)$ and $u=1/a$.
In \eqref{eq:strip} we have $r=2$, $9\le u\le250/21$ and
$\ell\le L(u)=\log((u-1)/2+1/420)$. At the right endpoint,
\begin{equation}\label{eq:exp}
 \frac{229}{42}+\frac1{420}
 <\sum_{j=0}^7\frac{(56/33)^j}{j!}<\exp(56/33).
\end{equation}
The first inequality follows on clearing denominators. Thus $L(u)<56/33<2$.
Since $L(u)\ge\log4>1$ and $uL'(u)>1$, the function $u(2-L(u))$
decreases. Consequently
\[
 O-\frac{M_b}2\ge O(1-\ell/2)>
 \frac7{50}u(2-L(u))>
 \frac7{50}\frac{250}{21}\left(2-\frac{56}{33}\right)=\frac{50}{99}.\qedhere
\]
\end{proof}

\begin{corollary}[Separation by a signed singleton count]\label{cor:separate}
There is a unique $c_{\mathrm s}$ with
\begin{equation}\label{eq:cs}
 D(21/250,c_{\mathrm s})=\tfrac12,\qquad
 \frac{4891}{10000}<c_{\mathrm s}<\frac{4892}{10000}.
\end{equation}
Suppose $c_{\mathrm s}\le c<1/2$, $21/250\le a\le a_*(c)$ and
$(1-a)/2\le b\le (1-a)/2+a/420$. There are measures in
$\mathcal M_4(a,c)$ with $\nu(\Si_1)=0$. Every such measure satisfies
\begin{equation}\label{eq:detect}
 \Delta(\mu B_b)<-\frac{200}{99}.
\end{equation}
With $\Delta(\mu B_b)=0$ in addition to \eqref{eq:profiles}, the
surviving mass exceeds $50/99$ even without the support restrictions.
For the fixed cutoff $a=21/250$, complete removal in
$\mathcal M_4(a,c)$ is possible precisely for $c\ge c_{\mathrm s}$.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:signedcorners} and the monotonicity argument in
Theorem~\ref{thm:curve} prove \eqref{eq:cs}. The exact condition at
$a=21/250$ follows from Theorem~\ref{thm:four}. As
$c_{\mathrm s}>c_\dagger$ and $a_*(c_{\mathrm s})=21/250$,
Theorem~\ref{thm:curve} gives existence throughout the stated range.
We have $a\le a_*(c)<1/10<1/9$ and
$b\le229/500+1/5000<c_{\mathrm s}$. Taking
$g(s)=\ind_{\{s\le b\}}$ in $A_1(g)$ gives $\Delta B_b=0$.
By Corollary~\ref{cor:stability} and \eqref{eq:half},
$\nu(\Si_1)>50/99+\Delta(\mu B_b)/4$. Both bounds follow.
\end{proof}

\section{A signed pair count through five factors}\label{sec:five}

For changes through four factors, Lemma~\ref{lem:balance} gives
\eqref{eq:pair} for all $a,c$ in the model. Thus $\Delta(\mu A_2)=0$
fixes the atom at its reference mass. Let $\calD_5$ be the set of
admissible points of $\Si_5(a)$ with every coordinate below $c$,
and put $D_5(a,c)=\sig_5(\calD_5)$.
Write $\pmin_5^{\mathrm{pair}}(a,c)$ for the infimum over
$\nu\in\mathcal M_5(a,c)$ satisfying $\Delta(\mu A_2)=0$.

\begin{theorem}[The signed pair constraint]\label{thm:five}
Let $\nu\in\mathcal M_5(a,c)$ and assume $\Delta(\mu A_2)=0$. Then
\begin{equation}\label{eq:five}
 \nu(\Si_1)\ge 1-\min\left\{\frac45(B+D),\,4D_5\right\}.
\end{equation}
For $21/250\le a<1/3$ one has
\begin{equation}\label{eq:seven}
 \nu(\Si_1)>\frac{19}{100}\quad(0<c<1/2),\qquad
 \nu(\Si_1)>\frac14\quad(0<c\le49/100).
\end{equation}
For every $0<a<1/3$ with $0<c<1/2$ and $c\le3a$ one has
\begin{equation}\label{eq:fiveexact}
 \pmin_5^{\mathrm{pair}}(a,c)=1-4D_5(a,c),
\end{equation}
with a bounded-density extremizer.
\end{theorem}

Aquila~\cite[Section~13.3]{Aquila2} bounds the deficit by
$2\nu_4(B_4)+4\nu_5(B_5)$ for free profiles with every coordinate
below $1/2$ and every pair sum at least a prescribed level in
$[1/3,1/2)$. Here the cutoff is on individual coordinates and
\eqref{eq:gap} restricts all proper subsums. The signed pair count
together with the ordinary count forces zero net change on layer
four. The fourth ordinary observation then confines the net change
on layer five to $\calD_5$.

\begin{proof}[Proof of \eqref{eq:five}]
Use $t_k$ and $\rho$ as in Section~\ref{sec:balance}. Write $u_k$ for
the change on the part of layer $k$ with a large coordinate. The two
conditions $\Delta A_2=\Delta(\mu A_2)=0$ preserve the small-pair
count separately on the two parity classes. Each admissible quadruple
has three small pairs, so $3t_4=0$. On the changed support,
\[
 1+\sum_{j=1}^4 A_j=2^{k-1},\qquad
 \mu+3P_1-3+2^{k-1}=6\ind_{\{k=4\}}+12\ind_{\{k=5\}}.
\]
The first identity counts one member of each complementary pair of
subsets, including the empty set. The second follows by substitution.
Applying $\Delta$ and using the preservation of odd mass gives
\begin{equation}\label{eq:t5}
 -3\rho=6t_4+12t_5,\qquad t_5=-\rho/4,\qquad t_3=5\rho/4.
\end{equation}

Let $v$ be the change of the small-pair count on layer five. The odd
pair constraint gives $u_3+v=0$. Each of the ten pairs on layer five
is small or has a small complementary triple, exclusively. The triple
constraint therefore gives $u_4+10t_5-v=0$. Hence $u_3+u_4=5\rho/2$ and
\[
 -5\rho/4=(t_3-u_3)+(t_4-u_4)\ge-B-D .
\]
On the changed support, a small four-element subset is precisely the
complement of a large coordinate in a quintuple. Thus $u_5=\Delta A_4=0$.
It follows that $-\rho/4=t_5=(\nu-\sig)(\calD_5)\ge-D_5(a,c)$, proving
\eqref{eq:five}.

On $\calD_5$ the pairs of sum greater than $1-c$ form an intersecting
family of edges. Such a family is a star or is contained in a triangle.
Indeed, if two edges share a vertex, an edge avoiding that vertex must
join their other endpoints, and then every edge lies in the triangle.
There are at most four large pairs, so $6\le A_2\le10$.
If $c\le3a$, every triple has sum at least $3a\ge c$. Thus every pair in an admissible
quintuple is small. A large coordinate in a quadruple would leave a
small triple, so $u_4=0$. The preceding identity for
$(t_3-u_3)+(t_4-u_4)$ now yields the stronger bound $\rho\le4B/5$.
\end{proof}

\subsection{A uniform estimate for the fifth layer}

As $c\uparrow1/2$ the gap disappears apart from null hyperplanes,
but the condition on single entries remains. Monotone convergence gives
\begin{equation}\label{eq:limit5}
 \lim_{c\uparrow1/2}D_5(a,c)=
 \sig_5\{x\in\Si_5(a):\max_i x_i<1/2\}.
\end{equation}
For $a<1/8$ the omitted region has positive mass, since a coordinate
can exceed $1/2$ on a relatively open set. We first bound the entire
fifth layer and then subtract explicit regions excluded from $\calD_5$.

\begin{lemma}\label{lem:fifth}
One has $T_5(250/21)<43/200$.
\end{lemma}
\begin{proof}
For $0\le z<1$ put
\[
 t=\frac{4z}{(1-z)^2},\qquad
 Y_j(z)=T_j(j+t)=\sum_{n\ge0}c_{j,n}z^n.
\]
Here $Y_1=1$, and $Y_j(0)=0$ for $j\ge2$. By \eqref{eq:rec},
\begin{equation}\label{eq:ode}
 Y_j'(z)=Y_{j-1}(z)\frac{\mathrm d}{\mathrm dz}
     \log\frac{1-2b_jz+z^2}{(1-z)^2},
 \qquad b_j=\frac{j-3}{j-1}.
\end{equation}
For $2\le j\le5$ put $\theta_j=\arccos b_j$. The two zeros of the
quadratic in \eqref{eq:ode} lie on the unit circle. Expanding the
logarithmic derivative on $|z|<1$ proves convergence there and gives
\begin{equation}\label{eq:coeff5}
 n c_{j,n}=2\sum_{i=0}^{n-1}
       (1-\cos((n-i)\theta_j))c_{j-1,i}\qquad(n\ge1).
\end{equation}
In particular the coefficients are nonnegative and $c_{j,n}=0$ for
$n<j-1$. We have $c_{2,n}=4/n$ for odd $n$ and zero otherwise.
There are at most $n/2$ positive odd indices below $n$, so $c_{3,n}\le8$.
For $j=4,5$ and $n\ge j-1$, set $m=n-j+2$. The cosine sum gives
\[
 \sum_{k=1}^{m}(1-\cos(k\theta_j))
 =m+\frac12-\frac{\sin((m+1/2)\theta_j)}{2\sin(\theta_j/2)}
 \le m+\frac32\le n ,
\]
since $\theta_j\ge\pi/3$. Only $i\ge j-2$ contribute in
\eqref{eq:coeff5}, whence $c_{4,n}\le16$ and $c_{5,n}\le32$.

At $t=145/21$ we have $z<r=125/263$, as
$4r/(1-r)^2>145/21$. To evaluate the initial polynomial using only
rational operations, multiply \eqref{eq:ode} by
$(1-z)(1-2b_jz+z^2)$ and compare coefficients. With negative indices
understood as zero, this gives
\begin{equation}\label{eq:rat5}
\begin{split}
 n c_{j,n}={}&(1+2b_j)\bigl((n-1)c_{j,n-1}-(n-2)c_{j,n-2}\bigr)\\
 &+(n-3)c_{j,n-3}
   +\frac4{j-1}(c_{j-1,n-1}+c_{j-1,n-2}).
\end{split}
\end{equation}
For instance the initial contribution is
\[
 \sum_{n=4}^7c_{5,n}r^n
 =r^4\left(\frac49+\frac{32}{15}r+\frac{688}{135}r^2
                     +\frac{7456}{945}r^3\right).
\]
Substitution in \eqref{eq:rat5} and clearing denominators, grouping
the powers $4$--$7$, $8$--$11$ and $12$--$16$ in order, yields
\[
 10^5\sum_{n=4}^{16}c_{5,n}r^n<17640+3650+188=21478 .
\]
The tail is at most $32r^{17}/(1-r)<2/10^4$. Consequently
$T_5(250/21)<(21478+20)/10^5<43/200$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:seven}]
Let $a_0=21/250$, $R=4a_0$, $h=1/2-R=41/250$. For $a\ge a_0$
we can bound $D_5(a,c)$ by restricting $\sig_5$ on $\Si_5(a_0)$.
Write $J$ for the mass with some entry at least $1/2$. Mark the
unique entry $1-r\ge1/2$. The other four sum to $r$, their product
is at most $(r/4)^4$, and their projected volume is $(r-R)^3/3!$.
Consequently
\begin{equation}\label{eq:omitted}
 J\ge\frac{5}{5!}\frac{4^4}{3!}
 \int_R^{1/2}\frac{(r-R)^3}{r^4(1-r)}\dd r
 =\frac{16}{9}\int_R^{1/2}(r-R)^3 g(r)\dd r,
 \quad g(r)=\frac1{r^4(1-r)} .
\end{equation}
The function $g$ is log-convex. Jensen's inequality with probability
density $4(r-R)^3/h^4$ and mean $R+4h/5$ gives
\[
 J\ge\frac{4h^4}9 g(R+4h/5)
 =\frac{1103812890625}{87152156955648}>\frac1{80}.
\]
By Lemma~\ref{lem:fifth} and \eqref{eq:five},
\[
 \nu(\Si_1)\ge1-4D_5>1-4(43/200-1/80)=19/100 .
\]

Now let $c\le49/100$. On $\Si_5(a_0)$ also exclude vectors with a pair
sum in $I=[49/100,51/100]$. These vectors are disjoint from the region
counted by $J$. A pair containing an entry at least $1/2$ has sum
at least $1/2+a_0$, and a pair avoiding that entry has sum at most
$1/2-2a_0$. Two pairs in $I$ cannot be disjoint since they would
leave at most $1/50$ for the last coordinate. The intersecting
family argument above therefore bounds their multiplicity by four.

Mark a pair of sum $z$ and rescale the pair and its complementary
triple by their respective sums. Since $\binom52/5!=1/(2!3!)$, the
additional excluded mass is at least
\begin{equation}\label{eq:pairloss}
 \frac14\int_I T_2(z/a_0)T_3((1-z)/a_0)\frac{\dd z}{z(1-z)} .
\end{equation}
By \eqref{eq:rec} and the logarithm bound in \eqref{eq:tripleder},
$T_2(z/a_0)\ge\log(29/6)>\log(143/30)>3/2$.
The triple has normalized cutoff at most $6/35$. Its projected area
is at least $(17/35)^2/2$, and its coordinate product is at most $1/27$.
Thus $T_3((1-z)/a_0)\ge(9/4)(17/35)^2>1/2$. Since $z(1-z)\le1/4$,
\eqref{eq:pairloss} exceeds $3/200$. This improves the lower bound
to $19/100+4(3/200)=1/4$, strictly.
\end{proof}

\subsection{An extremizer through five factors}

\begin{proof}[Proof of \eqref{eq:fiveexact}]
If $D_5=0$, take the reference measure. Otherwise, since $c\le3a$,
all ten pairs in $\calD_5$ are small. Their mean sum is $2/5$,
so $c>2/5$ and $a>2/15$. In particular $4D_5\le4T_5(250/21)<1$
by Lemma~\ref{lem:fifth}.

\subhead{The available triples}
Merge two disjoint pairs of a quintuple in $\calD_5$, leaving one
singleton. Each of the fifteen choices gives a triple in $\calB$.
For a merged entry $w<c$ with $w>2a$, the integral for an unordered
split is at most
\[
 \int_a^{w/2}\frac{w\dd t}{t(w-t)}
 =\log((w-a)/a)\le\log2 .
\]
It is zero if $w\le2a$. Dropping restrictions between the two splits
gives
\begin{equation}\label{eq:merge5}
 15D_5\le3(\log2)^2B .
\end{equation}
Indeed, fixing the unmerged entry leaves two independent split
integrals with unit Jacobian for the change to sums and split
coordinates. The marked weight $15/5!=1/8$ equals $(3/3!)/4$,
where the factor four accounts for ordering each pair. In particular
$5D_5<B$.

\subhead{Restoration of the observations}
Take $\kappa=\sig_5|_{\calD_5}$ and
$\lambda=(5D_5/B)\sig_3|_{\calB}$. Remove these measures and mass
$4D_5$ at the atom. For each pair $(x_i,x_j)$ of a removed quintuple
place one copy of its mass at $(x_i,x_j,1-x_i-x_j)$. Denote the
symmetrized sum by $U$. It has mass $10D_5$. These changes occur on
odd layers and have total mass zero. Each new triple has precisely
its designated small pair and lies outside $\calB$. Thus every
ordinary pair test and the signed pair count are restored. No
sublist of length at least three is small.

Each entry of the quintuple occurs in four lifted pairs. Hence
$LU=4L\kappa$. With $L,R$ as in Section~\ref{sec:balance}, put
\begin{equation}\label{eq:nufive}
 \beta=L\lambda-3L\kappa,\qquad
 \nu=\sig-4D_5\delta_{(1)}-\lambda-\kappa+U+R\beta .
\end{equation}
This corrects every singleton test. The even correction has total
mass $3\cdot5D_5-3\cdot5D_5=0$. All added points satisfy the gap.

\subhead{Nonnegativity}
For a marked entry $s$ let $T=1-s$ and group the other four entries
into two pairs of sums $w,T-w$. Both sums are below $c\le3a$.
For each sum the ordered split integral is at most $2\log2$ on
its allowed range. Apply these bounds first, and then extend the
range of $w$ to $[2a,T-2a]$. Relative to $\dd\eta=\dd s/(s(1-s))$
the mark contributes $5/5!=1/24$. On every nonempty slice we obtain
\begin{equation}\label{eq:markfive}
 \frac{\mathrm d L\kappa}{\mathrm d\eta}\le
 \frac{(\log2)^2}{6}\int_{2a}^{T-2a}\frac{T\dd w}{w(T-w)}
 \le\frac{(\log2)^3}{3},
\end{equation}
since $T\le2c\le6a$. Thus $3L\kappa\le\eta$ and $\sig_2+R\beta\ge0$.
On the odd layers we have $4D_5<1$, $\kappa\le\sig_5$ and
$\lambda\le\sig_3$ by \eqref{eq:merge5}. The projections have bounded densities
as in Section~\ref{sec:balance}. This proves attainment.
\end{proof}

For $c>3a$ with $D_5>0$, the argument does not settle attainment
of the lower bound in \eqref{eq:five}. Large pairs can then have
small complementary triples, which require additional corrections.

\subsection{Examples}

The restriction to $\calD_5$ can be strict. If $1/6<a<1/5$ and
$1/3<c\le2a$, then neighbourhoods of the two barycentres give $B,T_5(1/a)>0$.
Yet no pair is small, and the mean of the ten pair sums is $2/5<1-c$.
Thus no quintuple is admissible, so $t_5=0$ and \eqref{eq:t5} fixes the atom.

\subhead{Attainment with $D_5>0$}
Take $a=19/100$ and $c=41/100$. At the equal quintuple every pair
sums to $2/5<c$, whereas at $(11/50,39/200,39/200,39/200,39/200)$
the first two entries sum to $83/200\in(c,1-c)$. These strict
inequalities persist in relative neighbourhoods, so
$0<D_5<T_5(1/a)$. Similarly, a neighbourhood of $(2/5,1/5,1/5,1/5)$
lies in $\calD$, giving $D>0$.

For $x_1,x_2\in[3/10,7/20]$ we have $x_3=1-x_1-x_2\in[3/10,2/5]$.
These triples lie in $\calB$, and $x_1x_2x_3\le1/27$ gives
$B\ge(27/6)(1/20)^2=9/800$. Translating each coordinate by $-a$
gives projected volume $(1-5a)^4/4!$ for $\Si_5(a)$. Hence
\[
 T_5(1/a)\le\frac{(1-5a)^4}{4!\,5!\,a^5}
 <\frac1{100000}<\frac{B+D}{5}.
\]
Thus $4D_5<4T_5(1/a)<4(B+D)/5$, so replacing $D_5$ by $T_5(1/a)$
in \eqref{eq:five} strictly weakens the bound. Since $c\le3a$ in this example,
\eqref{eq:fiveexact} shows that the stronger bound is attained.

\section{A conditional reformulation for reflected primes}\label{sec:application}

To deduce a representation of an even integer from the scalar
inequality of Section~\ref{sec:scalar}, one needs an arithmetic
estimate that we do not prove. The reflected sequence
$N-p$ occurs also in central M\"obius divisor sums~\cite{Wakid}.
Fix $(a,b)$ as in \eqref{eq:strip}.

Call $m>1$ eligible if it is squarefree and its prime factors are at
least $m^a$. Set $G(m)=0$ for all other $m>1$. For eligible $m$,
apply \eqref{eq:detector} to its normalized prime logarithms. Since
$r=2$, this gives
\begin{equation}\label{eq:intG}
 G(m)=\frac{1-\mu(m)}{2}
       \left(1-\frac12\sum_{\substack{p\mid m,\ p\ \mathrm{prime}\\p\le m^b}}1\right)
 \qquad(m\ \text{eligible}).
\end{equation}
The pointwise proof of Theorem~\ref{thm:scalar} gives $G(m)\le\ind_{\mathbb P}(m)$ for every $m>1$, including the case $p=m^b$ for a prime divisor $p$. Thus for each even $N\ge4$ and any nonnegative weights $w_p$ on primes in $I=(N/3,N/2)$,
\begin{equation}\label{eq:arith}
 \sum_{\substack{p\in I\\N-p\in\mathbb P}} w_p
 \ \ge\ \sum_{p\in I} w_pG(N-p).
\end{equation}
Here $p$ runs over primes. The summands on the right may be negative.

To state an arithmetic requirement exactly, choose a positive normalization $X_N$. Form a measure $\nu_N$ by placing mass $w_p/X_N$ at the normalized logarithmic vector of each eligible $N-p$, symmetrized over coordinate permutations. This measure need not be absolutely continuous. The pointwise inequality and the proof of \eqref{eq:stability} apply to it without any such assumption. Set $E_N(f)=\int f\dd(\nu_N-\sig)$. The normalized left side of \eqref{eq:arith} is at least
\begin{equation}\label{eq:aritherror}
 O-\frac{M_b}{2}
 +\frac{E_N(1)-E_N(\mu)}{2}
 -\frac{E_N(B_b)-E_N(\mu B_b)}4 .
\end{equation}
In particular, if there is no prime $p\in I$ for which $N-p$ is prime,
then \eqref{eq:half} and \eqref{eq:aritherror} imply
\begin{equation}\label{eq:defect}
 2E_N(1)-2E_N(\mu)-E_N(B_b)+E_N(\mu B_b)<-\frac{200}{99}.
\end{equation}
Suppose that for some choice of nonnegative weights and positive
normalizations $X_N$, the left side of \eqref{eq:defect} is at least
$-200/99$ for every sufficiently large even $N$. Then each such $N$
has a representation $N=p+q$ with $p,q$ prime and $p\in I$. Equality
suffices because \eqref{eq:half} is strict.

For this criterion to yield an independent arithmetic estimate, the
weights and normalization must be specified without using a
representation of $N$. The continuous model bounds the reference term
in \eqref{eq:aritherror} but leaves this arithmetic estimate unproved.

\phantomsection
\pdfbookmark[1]{References}{references}

\end{document}